\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.88]{helvet}
\usepackage[final,protrusion=true,expansion=true]{microtype}
\usepackage[a4paper,textwidth=153mm,top=27mm,bottom=26mm,
            headheight=16pt,headsep=14pt,footskip=30pt]{geometry}
\usepackage{graphicx,booktabs,xcolor,caption,fancyhdr,needspace,titlesec}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{18516A}
\definecolor{ink}{HTML}{152F42}
\definecolor{slate}{HTML}{475F6E}
\definecolor{hairline}{HTML}{A8BCC6}
\hypersetup{
  pdftitle={Can Learning Rates Match the Recovery Time and Path of Bilinear Attention?},
  pdfauthor={},pdfsubject={Preprint},pdflang={en},
  colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
  pdfstartview=FitH,pdfdisplaydoctitle=true}
\renewcommand{\arraystretch}{1.09}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 1.5pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 1pt minus 1pt}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\color{slate}\thepage}%
  }

\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\normalfont\fontsize{15.5}{18.5}\selectfont\bfseries\color{ink}}
  {\color{accent}\thesection}{.75em}{}
\titleformat{\subsection}{\normalfont\fontsize{12.2}{15.5}\selectfont\bfseries\color{ink}}
  {\color{accent}\thesubsection}{.7em}{}
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\section}{0pt}{17pt plus 2pt minus 2pt}{7.5pt}
\titlespacing*{\subsection}{0pt}{12pt plus 1pt minus 2pt}{5pt}
\titlespacing*{\paragraph}{0pt}{8pt plus 1pt minus 1pt}{.55em}
\newcommand{\preprinttitle}{%
  \thispagestyle{first}%
  \pdfbookmark[1]{Abstract}{abstract}%
  \begingroup\centering
  {\sffamily\color{accent}\fontsize{9}{11}\selectfont\bfseries
   \textls[190]{PREPRINT}\par}
  \vspace{11pt}
  {\fontsize{19.65}{24.8}\selectfont\bfseries\color{ink}
   Can Learning Rates Match the Recovery Time\\
   and Path of Bilinear Attention?\par}
  \endgroup
  \vspace{17pt}}
\renewenvironment{abstract}{%
 \par\begingroup\setlength{\leftskip}{16pt}\setlength{\rightskip}{16pt}%
 {\centering\color{ink}\bfseries Abstract\par}\vspace{4pt}%
 \fontsize{10.4}{13.1}\selectfont\noindent}{\par\endgroup\vspace{2pt}}

\newcounter{theorem}
\newenvironment{theorem}[1][]{%
  \par\addvspace{13pt}\noindent\begin{minipage}{\linewidth}%
  \refstepcounter{theorem}%
  \bookmark[level=2,dest=theorem.\thetheorem]{Theorem \thetheorem. #1}%
  \vspace{2pt}\fontsize{11.7}{14.6}\selectfont
  \noindent{\color{accent}\bfseries Theorem \thetheorem.}\enspace
  {\bfseries\color{ink}#1}\par\vspace{3pt}\normalsize%
  \setlength{\parskip}{3pt}\setlength{\parindent}{0pt}%
  \setlength{\abovedisplayskip}{8pt}\setlength{\belowdisplayskip}{8pt}%
  \setlength{\abovedisplayshortskip}{4pt}\setlength{\belowdisplayshortskip}{5pt}%
  \noindent\ignorespaces}{%
  \par\vspace{7pt}{\color{hairline}\hrule height .55pt}%
  \end{minipage}\par\addvspace{11pt}}
\newcommand{\appentry}[2]{%
  \noindent\hyperref[#1]{\makebox[1.9em][l]{\bfseries\ref*{#1}}#2%
  \hfill\makebox[1.7em][r]{\pageref*{#1}}}\par}
\newcommand{\appendixguide}{%
  \section*{Appendices}\markboth{Appendices}{}%
  \begingroup\small\setlength{\parskip}{3.3pt}
  \appentry{app:forces}{Forces and clocks}
  \appentry{app:budget}{Optimal waiting under a cap}
  \appentry{app:arcs}{The bilinear flow and its passage time}
  \appentry{app:curve}{Proof of the curve criterion}
  \appentry{app:exact}{Exact tracking and its obstruction}
  \appentry{app:split}{What split query rates can realize}
  \appentry{app:long}{Long-time behavior and the release assumption}
  \appentry{app:protocol}{Experiments and reproducibility}
  \endgroup\vspace{9pt}{\color{hairline}\hrule height .45pt}}

\newcommand{\gapinterval}[3]{%
  \makebox[3.4em][r]{$#1$}\hspace{.28em}\makebox[7.25em][l]{$[#2,\,#3]$}}

\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Bfn}{\operatorname{Beta}}
\newcommand{\eps}{\epsilon}
\newcommand{\loss}{\mathcal L}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\bil}{\mathrm{bil}}
\newcommand{\lin}{\mathrm{lin}}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\RR}{\mathcal R}
\newcommand{\Vi}{V_\infty}
\newcommand{\op}{\mathrm{op}}
\newcommand{\pa}{\mathrm{path}}
\newcommand{\ars}{\operatorname{arsinh}}
\newcommand{\Dt}{\mathcal D}

\begin{document}
\preprinttitle
\begin{abstract}
An attention head can learn a frequent retrieval task while confidently selecting a distractor on a rare one. Once each task gains a private query component, can learning rates alone explain recovery? We compare bilinear scores with their linearization at the same checkpoint. Recovery occurs when the rare target first receives at least half the attention. For population gradient flow from late checkpoints in a three-key model, we optimize the leading exponent of the linearized recovery time over bounded positive matrix and query rates. If the query-to-matrix rate ratio is capped below a threshold, all schedules fail for sufficiently large initial margins. Above it, a constant ratio at the cap is optimal to leading order. In one example the exponents match, yet no nonnegative schedules for these groups reproduce the joint margin curve under any increasing change of clock. Splitting shared and private query rates restores exact tracking. In discrete experiments, delaying a rate change by 1,000 updates reversed the ranking while increasing both mean capped waits.
\end{abstract}

\section{Introduction}\label{sec:intro}
Two retrieval tasks share a single attention query. The head retrieves the right value on the frequent task but puts almost all its weight on a distractor on the rare task. We now give each task a private query component, a change we call \emph{release}. Will further training correct the mistake?

We measure recovery by the first time the rare target receives at least half the attention. Consider two runs of a linearized head on different keys. A million updates after release, the rare target weights were $1.42\times10^{-11}$ and $1.44\times10^{-11}$. The first run recovered after more than 300 million updates. An interval bound rules out recovery in the second under the original update rule (Appendix~\ref{app:pilot}). At a fixed budget, extreme delay and permanent failure can look nearly identical.

Private queries available from the start might prevent the mistake. Late release lets us study its correction. We train two heads from the same checkpoint. One trains both factors of a matrix--query product. The other trains its first-order expansion. Both retain the softmax and learn the readout. At equal initial rates even the score velocities agree, although the scores can differ after one update.

Does recovery require the bilinear product? In 47 of 384 paired settings in a pilot study, the bilinear head recovered within a million updates while the linearized head did not. We replayed those 47 cases from release, changing only the linearized head's rates after 1,000 steps. \emph{All 47 then recovered within the budget.}

\begin{figure}[htbp]
\centering
\includegraphics[width=.775\linewidth]{figures/timing.pdf}
\caption{\textbf{The same final rates give different rankings.} Both heads gain private queries at step 0. We vary when one head linearizes its scores and when both adopt a query-to-matrix rate ratio of eight. In the last row they share 1,000 bilinear updates. Each wait is capped at 200,000 steps. Positive mean gaps (linearized minus bilinear) favor the bilinear head. Bars give 95\% paired bootstrap intervals over 48 validation seeds (96 pairs per key count).}
\label{fig:timing}
\end{figure}

Factorization can precondition gradient descent \citep{arora}. In self-attention, relative learning rates across the query--key and output--value circuits can explain differences in attention concentration \citep{vashisht}. We vary rates \emph{within} the score map. How much of bilinear recovery can a linearized head reproduce by adjusting the rates of the matrix and the queries?

We study population gradient flow with two tasks and three keys per task. At release a large query and a dominant rank-one matrix component favor the frequent task. Theorem~\ref{thm:time} optimizes the leading term of the log recovery time over bounded linearized rates. In one example, raising the cap on the query-to-matrix rate ratio from $2.5$ to $3$ lets the linearized head match the exponent of a bilinear head trained at unit rates.

How does recovery affect the frequent task? We track its target's lead as the rare distractor loses ground. For part of the same trajectory, the bilinear head gives up more of this lead per unit of rare correction than either rate group permits. Even without a cap, no nonnegative schedules for the two groups can match the joint margin curve to leading order under any increasing change of clock. Theorem~\ref{thm:path} characterizes when such a match is possible. Separate rates for the shared query and the two private components permit exact tracking in this example.

Does it matter \emph{when} the rates change? We extrapolated our constant-ratio formula to discrete training on perturbed keys. With a delayed switch it picked the earlier head in only 8 of 96 pairs. On separate validation seeds, switching at release favored the linearized head on average. Waiting 1,000 steps favored the bilinear head, even though \emph{both} mean waits increased. Linearizing at the switch reversed the ranking again (Figure~\ref{fig:timing}).

\section{Retrieval after query release}\label{sec:model}
We call the frequent and infrequent tasks the \emph{common} and \emph{rare} rows. Both continue training after release. Correcting the rare row can therefore change the scores on the row that was already correct.

\Needspace{10\baselineskip}
\subsection{What the linearization preserves}
Row $i\in\{1,2\}$ has fixed keys $x_{ij}\in\R^p$ and independent centered values $Y_{ij}\in\R^{d_v}$ with positive definite covariance $\Sigma_i$ of trace one. The target is $Y_{i1}$. A single head with a shared trainable readout $V$ predicts
\[
 P_{ij}=\frac{\exp(x_{ij}^\top z_i)}{\sum_l\exp(x_{il}^\top z_i)},\quad
 \widehat Y_i=V\sum_j P_{ij}Y_{ij},\quad p_i=P_{i1}.
\]
We train on the population risk
\[
  \loss=\frac12\sum_i\omega_i\,\mathbb E\bigl\lVert\widehat Y_i-Y_{i1}\bigr\rVert^2
  \qquad\text{with}\quad (\omega_1,\omega_2)=(1,\eps),\quad 0<\eps<1.
\] We measure time $\tau$ from release and record the first passage
\begin{equation}\label{eq:event}
 W=\inf\{\tau\ge0:p_2(\tau)\ge1/2\},\qquad \inf\varnothing=\infty .
\end{equation}
At release $M=M_b\in\R^{p\times n}$ and $q_1=q_2=Q\in\R^n$. Each query is the sum of a shared vector and a newly available private vector initialized at zero. Write $\delta M=M-M_b$ and $\delta q_i=q_i-Q$. We compare two score maps,
\begin{equation}\label{eq:maps}
\begin{aligned}
 z_i^\lin&=M_bQ+\delta M Q+M_b\delta q_i,\\
 z_i^\bil&=Mq_i=z_i^\lin+\delta M\delta q_i .
\end{aligned}
\end{equation}
Both heads retain the full softmax and learn $V$ at the same fixed rate $\lambda_V>0$. The matrix rate is $\alpha$ and the shared and private query rates are $\rho\beta$ and $(1-\rho)\beta$, respectively. Here $0\le\rho<1$. With $\Gamma_{ii}=1$ and $\Gamma_{12}=\Gamma_{21}=\rho$, gradient flow gives
\[
 \dot M=-\alpha\nabla_M\loss,\qquad
 \dot q_i=-\beta\sum_j\Gamma_{ij}\nabla_{q_j}\loss.
\]
Gradients are taken through each head's own score map. At release the product $\delta M\delta q_i$ and its first derivatives vanish. Scores, loss and parameter gradients therefore agree, as do instantaneous score velocities at equal initial rates. At equal rates, one finite gradient step gives the vector difference $\delta M\delta q_i$ in \eqref{eq:maps}.

The distinction persists in continuous time. In the equation
\[
 \dot z_i=-\sum_j\mathcal K_{ij}\nabla_{z_j}\loss,
\]
the response blocks are
\begin{equation}\label{eq:kernel}
\begin{aligned}
 \mathcal K^\bil_{ij}&=\alpha(q_i^\top q_j)I+\beta\Gamma_{ij}MM^\top,\\
 \mathcal K^\lin_{ij}&=\alpha\norm Q^2 I+\beta\Gamma_{ij}M_bM_b^\top .
\end{aligned}
\end{equation}
The linearized Jacobian is fixed. Its two contributions to the score velocity can still be reweighted. The bilinear head also changes the matrices being weighted.

\subsection{Two margins measure the competition}
To obtain sharp tests, we use three keys per row, ordered with the target first,
\[
 (f,0,-f),\qquad (-k,0,k),\qquad \norm f=1 .
\]
Let $a=f^\top k>1$, $\ell=k/a$ and $d=\norm\ell^2>1$. Measure each margin against the middle key. The common target leads by $m=f^\top z_1$. On the rare row the \emph{distractor} leads by $g=k^\top z_2$. Thus $p_2=e^{-g}/(1+e^{-g}+e^g)$, and passage from below occurs at $g=-\ars(1/2)$.

\Needspace{7\baselineskip}
We condition on a family of late releases
\begin{equation}\label{eq:release}
\begin{aligned}
 Q&=Lv,\quad \norm v=1, &\qquad M_b&=Lf v^\top+O(1),\\
 V(0)&=\Vi+o(1), & \Vi&=\Sigma_1(\Sigma_1+\eps\Sigma_2)^{-1}.
\end{aligned}
\end{equation}
Data, dimensions and $\lambda_V$ are fixed as $L\to\infty$. Appendix~\ref{app:long} constructs such a prefix starting inside a region of wrong selection. We condition on this family without assuming that a random start reaches it. The readout $\Vi$ minimizes risk when the common row retrieves its target and the rare row retrieves the last value. Initially $(m,g)/L^2\to(1,a)$.

\paragraph{Can both heads represent a good solution?} Yes. Hold $M=M_b$, set $V=I$ and take $q_1=-q_2=t v$ with $t\to\infty$. The score maps then coincide, both target probabilities tend to one and the risk tends to zero.

\paragraph{What can move a nearly invisible target?} For large $g$, the target has mass of order $e^{-2g}$. Put $A_i=\tr(V\Sigma_i)$, $B_i=\tr(V\Sigma_iV^\top)$ and $U_i=\sum_jP_{ij}^2$. Independence gives
\[
 \loss=\frac12\sum_i\omega_i(1-2p_iA_i+U_iB_i).
\]
On the rare row, moving mass $\delta$ from the dominant distractor to the middle key changes $U_2$ by $-2\delta(P_{23}-P_{22}-\delta)$. For $0<\delta<P_{23}-P_{22}$ this reduces the variance while keeping the target mass fixed. The middle key already has mass of order $e^{-g}$, which sets the scale of the initial correction.

Define $F=-\partial_m\loss$, $G=\partial_g\loss$ and $\Delta=m-g$. For large positive margins with $V\to\Vi$,
\begin{equation}\label{eq:force}
 F\sim H_0 e^{-m},\qquad G\sim H_0 e^{-g},\qquad
 \frac{G}{F}\sim e^\Delta ,
\end{equation}
where $H_0=\eps B_2(\Vi)>0$. The difference $\Delta$ removes the common saturation scale. Near $\Delta=0$ the two forces compete while the rare target can still be exponentially unlikely. Passage requires a further, sustained fall in $g$.

\section{How fast can a rate schedule recover?}\label{sec:speed}
Write $r=\beta/\alpha$ for the query-to-matrix rate ratio. Throughout the analysis take $0\le\rho<1/a$ and put
\[
 S=\frac{a(1-\rho)}{1-a\rho},\qquad r_c=S-1.
\]
The linearized head chooses $r$ under a cap $R$. The bilinear target uses fixed rates $(1,u)$, $u>0$. For this target assume
\begin{equation}\label{eq:H}
 H=S^2+u-1-d(S/a)^2\ne0 .
\end{equation}
This excludes a tangency at the end of recovery. The linearized budget result needs no such condition.

Improving the common margin initially strengthens the rare distractor. The cap limits how slowly its lead can grow relative to the common margin. By \eqref{eq:force}, the later the margins meet, the weaker the forces at the meeting.

\begin{theorem}[Waiting time under a rate budget]\label{thm:time}%
\setlength{\belowdisplayskip}{11pt}\setlength{\abovedisplayskip}{10pt}%
\setlength{\belowdisplayshortskip}{9pt}\setlength{\abovedisplayshortskip}{6pt}%
Under \eqref{eq:release} with $0\le\rho<1/a$, let $\mathcal U_R$ be the set of measurable schedules along the \mbox{trajectory satisfying}
\[
 0<c\le\alpha,\beta\le C_0,\qquad \beta/\alpha\le R
\]
almost everywhere, with fixed $1\le R\le C_0/c$. The bounds are common to all schedules and scales. Then
\begin{equation}\label{eq:budget}
 \lim_{L\to\infty}\;\inf_{\mathcal U_R}\,\frac{\log W_\lin}{L^2}
 =\begin{cases}
 +\infty & \text{if } R\le r_c,\\[4pt]
 \dfrac{SR}{R-r_c} & \text{if } R>r_c .
 \end{cases}
\end{equation}
If $R<r_c$, no admissible schedule reaches half attention for sufficiently large $L$. At $R=r_c$, the limit alone does not determine whether passage occurs. If $R>r_c$, any admissible constant pair at ratio $R$ attains the stated leading term. For fixed bilinear rates $(1,u)$ with $u>0$ satisfying \eqref{eq:H},
\begin{equation}\label{eq:biltime}
 T_\bil(u):=\lim_{L\to\infty}\frac{\log W_\bil}{L^2}
 =S\sqrt{1+\frac{S^2-1}{u}}.
\end{equation}
\end{theorem}

For $a=3/2$, $\rho=1/2$ and $d=13/9$, we have $S=3$ and $r_c=2$. The bilinear head at unit rates has exponent $9$. With $R=2.5$ the best linearized exponent is $15$, even with feedback. Raising the cap to $3$ lets a constant pair attain $9$. Matching this coefficient of $L^2$ in $\log W$ still allows the waiting times to differ by a large factor.

\paragraph{Why feedback cannot evade the bound.}
While the common task dominates, follow the growth of $g$ per unit increase in $m$. For linearized scores the limiting slope at ratio~$r=\beta/\alpha$~is
\[
 q(r)=a\frac{1+\rho r}{1+r}.
\]
It decreases with $r$. Suppressing the rare force would give a straight line at fixed ratio. The initial lead $g-m\sim(a-1)L^2$ can close along this line only if $q(r)<1$.

Can a weak rare force accumulate over the long wait? Use $m$ as a clock while $\delta=g-m$ is large. Let $q_L=q(R)+O(L^{-1})$ be the minimum slope at finite $L$ with $G$ suppressed. Restoring $G$, Appendix~\ref{app:budget} gives
\[
 \frac{\dd\delta}{\dd m}\ge -(1-q_L)-C_1e^{-\delta}.
\]
This bound allows both rates to depend on the entire history. For fixed $R>r_c$, reaching a large constant gap requires
\[
 m\ge m(0)+\frac{\delta(0)}{1-q_L}-O(1).
\]
The last unit of growth alone costs order $e^m/L^2$ in physical time. A constant pair at the cap realizes the bound up to a constant factor. At $R=r_c$, perturbing $M_b$ by $O(1)$ can turn a doubly exponential delay into permanent failure (Appendix~\ref{app:critical}).

\Needspace{10\baselineskip}
\paragraph{Why the product changes the answer.}
In the bilinear head the common task changes both factors, so the reference path bends. Temporarily suppress $G$ and use the accumulated common force as a clock, $\sigma=\int_0^\tau F\dd t$. The leading components of
\[
  \frac{q_1}{L},\qquad \frac{q_2}{L},\qquad
  \frac{M^\top f}{L},\qquad \frac{M^\top\ell}{L}
\]
along $v$ are $(s,t,x,b)$, initially all one. The common force gives
\begin{equation}\label{eq:common}
 t=1+\rho(s-1),\qquad x=b=\sqrt{\frac{s^2+u-1}{u}}.
\end{equation}
On this reference path $g/m\to at/s$. The margins meet at $s=S$, with $m/L^2\to Sx(S)$. The limiting gap $(g-m)/L^2$ stays positive on every compact subarc before this meeting. Appendix~\ref{app:arcs} controls the transition and subsequent fall in $g$. An earlier near encounter could change the exponent even with a transverse crossing (Appendix~\ref{app:early}).

\paragraph{What if both heads receive the same rates?}
Give both heads the same positive constant multipliers with ratio $r>r_c$ from release. The linearized coefficient is
\[
  T_\lin(r)=\frac{Sr}{r-r_c}.
\] Comparing its square with \eqref{eq:biltime} at $u=r$ yields a single crossover above $r_c$,
\begin{equation}\label{eq:cross}
 r_\times=S+\frac{1+\sqrt{4S+5}}{2}.
\end{equation}
Under \eqref{eq:H} at $u=r$, the bilinear exponent is smaller for $r_c<r<r_\times$ and larger for $r>r_\times$. In our example $r_\times\simeq5.562$. Here the benchmark moves with $r$. The comparison at cap three fixed the bilinear rates at one.

\paragraph{Matching the response to the common task.}
Take $f=v=e_1$, $k=(1.5,-1)^\top$ and $M_b=\diag(L,.4)$ at unit bilinear rates. Suppress $G$ and let the linearized head use
\[
  \alpha=e^\sigma,\qquad \beta=2e^{2\sigma}-e^\sigma
\]
in its own clock, holding both fixed after $\sigma=\log4$. The two reference margins now agree with their bilinear counterparts at every clock value up to the meeting. Restore $G$ in both heads and keep this schedule. The linearized head passes sooner, with
\[
 \lim_{L\to\infty}\frac{W_\lin}{W_\bil}\simeq 0.04849,
\]
because the responses to the rare force differ at the reference meeting (Appendix~\ref{app:controlled}). The ratio reaches five there, exceeding the earlier cap of three.

\paragraph{What happens after passage?}
At unit rates with $r_c>1$ and sufficiently large fixed $L$, the linearized rare target weight tends to zero as $\tau\to\infty$. If the risk at perfect attention with $V=\Vi$ is below $\eps/6$, the bilinear risk tends to zero. This stronger conclusion needs a separate argument (Appendix~\ref{app:long}).

\newpage
\section{Matching the time and matching the path}\label{sec:path}
In our running example a constant ratio matches the bilinear exponent at unit rates. Could it also reproduce the common margin at each stage of the rare task's recovery? To answer this question we need the direction of motion of both margins.

Write $w=(F,-aG)^\top$. Projecting \eqref{eq:kernel} gives
\begin{equation}\label{eq:response}
 \begin{pmatrix}\dot m\\ \dot g/a\end{pmatrix}=L^2\HH w,\qquad
 \HH=\begin{pmatrix}D&B\\ B&C\end{pmatrix}.
\end{equation}
For the linearized head, define $Z=M_bM_b^\top/L^2$ and $(P,Q_b,R_b)=(f^\top Zf,f^\top Z\ell,\ell^\top Z\ell)$. Then
\begin{equation}\label{eq:plane}
 \HH_\lin=\alpha\begin{pmatrix}1&1\\1&d\end{pmatrix}
 +\beta\begin{pmatrix}P&\rho Q_b\\\rho Q_b&R_b\end{pmatrix}.
\end{equation}
The entries $P,Q_b,R_b$ all approach one. The bilinear response varies with the factors. Its limiting entries are
\[
 D=s^2+ux^2,\quad B=st+\rho uxb,\quad C=dt^2+ub^2 .
\]
The limiting values of $(m,g/a)/L^2$ trace two arcs with coordinates $(sx,tb)$. The common arc $\CC$ follows \eqref{eq:common} for $1\le s\le S$. Set $T=S/a$ and $X=x(S)$. On the rare arc $\RR$, $t,b$ decrease from $(T,X)$ until one reaches zero, with
\begin{equation}\label{eq:rare}
 s=(a-\rho)T+\rho t,\qquad
 ub^2-dt^2=H,\qquad
 x=\left(1-\frac{1}{d}\right)X+\frac{b}{d} .
\end{equation}
On the common arc, $G/F$ vanishes away from the junction, so $B/D$ gives the slope of $g/a$ against $m$. On the rare arc, $F/G$ vanishes and $B/C$ gives the slope of $m$ against $g/a$. This switch of coordinates lets us follow the margin that is changing monotonically.

For a linearized head driven by the rare row alone, the two matrices in \eqref{eq:plane} give limiting slopes $1/d$ and $\rho$. A nonnegative mixture cannot exceed the larger of the two. The key question is whether this local restriction is the only obstruction to matching the entire curve.

\paragraph{Three senses of matching.} For \emph{curve matching}, consider linearized schedules that reach half attention. Write $y=(m,g)$ and let $\phi$ map $[0,W_\bil]$ continuously, strictly increasingly and onto $[0,W_\lin]$. The curve error for this alignment is
\[
 \sup_{0\le\tau\le W_\bil}
 L^{-2}\norm{y_\bil(\tau)-y_\lin(\phi(\tau))}_\infty .
\]
The optimal curve error is the infimum over these schedules and time changes (infinite if none exist).

\emph{Exact tracking} requires equal margins at every physical time through $W_\bil$. The common readout equation then gives identical readouts.

\emph{Operator matching} requires the same response to every projected force at each point through passage, equivalently equality of the two response matrices.

For the final comparison fix an affine family of query rates at release. The controller may move freely within that family. Its dimension counts independent rate choices, even if the controller uses a larger internal state. We ask for the smallest such dimension that achieves either exact tracking or operator matching.

\begin{theorem}[Which controls reproduce recovery?]\label{thm:path}%
Assume \eqref{eq:release}, $0\le\rho<1/a$ and \eqref{eq:H} for a fixed bilinear target $(1,u)$ with $u>0$.

\textbf{Original groups.} With nonnegative locally integrable rates in \eqref{eq:plane}, the optimal curve error tends to zero if and only if
\begin{equation}\label{eq:criterion}
 \max_{\RR}\frac{B}{C}\ \le\ \max\left(\rho,\frac{1}{d}\right).
\end{equation}
If \eqref{eq:criterion} fails, the limit inferior of the error is strictly positive. Regardless of \eqref{eq:criterion}, exact tracking is impossible for all sufficiently large $L$, even with signed locally integrable rates.

\textbf{Split queries.} Fix the matrix rate $\alpha>0$ and give the shared query and the two private queries independent rates, allowing a shared component even at $\rho=0$. The three rates must admit a common positive lower bound and finite upper bound along the path, uniform in all sufficiently large $L$. Define
\begin{equation}\label{eq:ceil}
\begin{aligned}
 A_{\pa}&=\min\left\{\min_{\CC\cup\RR}B,\ \frac{\min_{\RR}(C-B)}{d-1}\right\},\\[2pt]
 A_{\op}&=\min\left\{A_{\pa},\,1+\frac{(1-\rho)u}{d-1}\right\}.
\end{aligned}
\end{equation}
Exact tracking is feasible precisely for $\alpha<A_{\pa}$, and operator matching precisely for $\alpha<A_{\op}$. The respective minimum affine dimensions are two and three.
\end{theorem}

\paragraph{Where the curve separates.}
If the slope on an interior segment exceeds the right side of \eqref{eq:criterion}, take $c<1$ strictly between them on a shorter segment. Both terms in \eqref{eq:plane} make $m-cg/a$ nondecreasing while the forces are positive. On the bilinear segment the same quantity falls by order $L^2$. No alignment removes this discrepancy. Conversely, when the test holds, nonnegative mixtures of the two groups reproduce the limiting slopes on each arc. A query-only interval joins the arcs, even at equality (Appendix~\ref{app:curve}).

In the running example with $u=1$, the point $t=1$ gives
\[
 \frac{B}{C}=\frac{9(107+4\sqrt{42})}{1430}>\frac{9}{13}.
\]
The original groups therefore fail the curve test. Yet $A_{\pa}=A_{\op}=3/2$. Splitting query rates permits exact tracking at $\alpha=1$.

\paragraph{Why the grouping matters.}
The two matrices in \eqref{eq:plane} can send $w$ to collinear vectors as the force ratio changes. At an incompatible crossing, exact tracking would need a nonintegrable rate. Appendix~\ref{app:exact} treats the exceptional parameters where the first obstruction cancels.

With split rates we can add a symmetric matrix that annihilates $w$. This leaves the actual velocity unchanged and lets us hold the trace fixed, imposing one affine relation on three rates. Matching all forces removes that freedom. For example, changing only $d$ to $6$ permits curve matching and gives $A_{\pa}=1.5$ and $A_{\op}=1.1$. At matrix rate $1.25$ we can track the path exactly, but cannot match the response to all forces. Appendix~\ref{app:split} and Section~\ref{app:online} give the construction and a sensitivity example. The dimension count implies no robustness to rate errors.

The example with $d=6$ also separates two claims about the original groups. They can approximate the normalized curve after a change of clock, yet cannot track the same two margins in physical time. The distinction persists even if we allow signed rates for exact tracking.

\clearpage
\begin{figure}[htbp]
\centering
\includegraphics[width=.91\linewidth]{figures/comparison.pdf}
\caption{\textbf{Two tests on the same three-key geometry.} (a)~Points show $(\log W_\lin-\log W_\bil)/L^2$ from continuous flow. The solid curve is the common-ratio limit, which changes sign at $r_\times$. Positive values favor bilinear training. (b)~Fix the bilinear target at unit rates. The shaded part of the limiting rare arc exceeds the slope attainable by the original groups. The dot marks the witness at $t=1$.}
\label{fig:theory}
\end{figure}

\section{Rate interventions and their limits}\label{sec:tests}
We test the crossover in its own model, then examine rate changes in discrete training on perturbed keys. Delayed switches fall outside the theory.

\subsection{Does the speed ordering cross over?}
Take $f=v=e_1$, $k=(1.5,-1)^\top$ and $M_b=\diag(L,.4)$. Both heads receive constant multipliers $2(1,r)/(1+r)$. Figure~\ref{fig:theory}(a) compares the numerical log gap with its limit. At $L=32$ the normalized log gaps for $r=4$ and $8$ are $.7924$ and $-.2424$, close to the predictions $.8038$ and $-.2426$. At $r=5$ the gap changes from $-.0621$ at $L=4$ to $.0361$ at $L=6$. The asymptotic ordering can therefore reverse at finite scale.

\subsection{Do matched rate changes close the gap?}
We generate perturbed retrieval tasks with key dimension 16 and query width 8. Each pair shares 400 updates with a single query. Both heads then acquire private queries and train by population gradient descent with step $.25$. We use three keys, nine keys with six additional distant distractors, or three rare tasks sharing total weight $.02$ with three keys per row. We use 48 seeds at $\rho=.35$ and $.45$. We include every rare row, even those that do not pass by $h=200{,}000$ updates. Write
\[
 W^c=\min(W,h),\qquad D_h=\overline{W^c_\lin-W^c_\bil},
\]
where $W$ counts updates since release and the bar averages over all paired rows. A positive $D_h$ favors bilinear scores. We report pointwise 95\% paired bootstrap intervals, resampling whole seeds (Appendix~\ref{app:protocol}).

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{3.4pt}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Panel & Unit & Switch & \makebox[11em][c]{$D_h$ after switch}\\
\midrule
3 keys & 74/82 & 93/95 & \gapinterval{6{,}211}{3{,}344}{9{,}649}\\
9 keys & 62/73 & 88/89 & \gapinterval{5{,}883}{3{,}435}{8{,}642}\\
3 rare & 66/129 & 255/265 & \gapinterval{14{,}665}{12{,}333}{17{,}039}\\
\bottomrule
\end{tabular*}
\caption{Counts reaching half attention by 200,000 updates, linearized/bilinear. Both heads use either unit rates throughout or $(.5,2)$ after 1,000 unit-rate updates. Denominators are 96, 96 and 288 rare rows per head. The last column gives the mean capped wait difference in steps (linearized minus bilinear) with paired 95\% intervals.}
\label{tab:rates}
\end{table}

\Needspace{8\baselineskip}
The pilot changed rates only for the linearized head. Table~\ref{tab:rates} applies the same change to both heads on fresh seeds. The bilinear lead in passage rates shrinks by $6.25$ percentage points $[0,12.50]$ on three keys, $10.42$ $[4.17,16.67]$ on nine keys and $18.40$ $[9.72,27.08]$ on three rare tasks. The first interval includes zero. Even when nearly all runs recover, mean capped waits differ by thousands of steps.

\paragraph{Why independent distractors matter.}
To test the variance argument in Section~\ref{sec:model}, we fixed release probabilities and replaced six independent rare values with copies of the dominant wrong value. The median within-seed ratio of rare score-gradient norms, independent over copied, was $8.68$. Copying removes the variance reduction from exchanging attention between these positions. Other loss terms also change, so the intervention cannot isolate a single gradient term (Appendix~\ref{app:copy}).

\subsection{Does it matter when the rates change?}
To test transfer, we projected the leading key differences onto a single parameter $a$ and applied \eqref{eq:cross} at ratio eight. This extrapolates from symmetric keys to perturbed ones. Delaying the switch by 1,000 updates also violates the fixed-ratio assumption. With that delay the rule picked the earlier head in only 8 of 96 three-key pairs. With ratio eight from release, it matched all 96 pairs but always predicted the linearized head. This discrepancy prompted a timing test on 48 further seeds.

In Figure~\ref{fig:timing} all validation protocols use the same release per setting and the same final rates $(2/9,16/9)$. In the first two comparisons we linearize at release. We switch both heads immediately or after 1,000 separate unit-rate updates. Delaying the switch increases $D_h$ by $7{,}722$ steps $[5{,}122,10{,}662]$ on three keys and $8{,}593$ $[5{,}909,11{,}537]$ on nine. On three keys the means rise from $19{,}133$ to $41{,}031$ for the linearized head and from $19{,}724$ to $33{,}900$ for the bilinear head. Both slow down, but the linearized head loses more time.

In the third comparison we linearize at step 1,000 of the delayed bilinear run, retaining the readout and each query. The mean gap $D_h$ falls from $+7{,}131$ to $-598$ steps on three keys and from $+7{,}043$ to $-1{,}213$ on nine. Re-expansion changes both the state and the tangent map, so we cannot attribute this reversal to either alone.

The horizon also matters. On nine keys the delayed difference is $-164$ at 10,000 updates and $+1{,}687$ at 50,000. In a post hoc scan from 10,000 to 200,000 updates, the change in $D_h$ from delaying the switch remained positive at every integer horizon in both panels. This descriptive check uses the same sample.

\clearpage
\begingroup
\setlength{\parskip}{3pt}
\linespread{1.12}\selectfont
\section{Related work}
\paragraph{What can factorization explain?}
In deep linear networks, factorization can act as a preconditioner \citep{arora}. In linear attention, merging the key and query matrices changes how the model learns successive features \citep{linear}. For softmax attention, separate training of these matrices has been linked to nuclear-norm implicit regularization in separable classification \citep{sheen}. A connection to matrix factorization also motivates preconditioning for in-context regression \citep{goel}.

The closest rate comparison concerns next-token prediction. There, faster learning in the query--key circuit relative to the output--value circuit sharpens attention \citep{vashisht}. We keep the readout rate fixed. The two rates in \eqref{eq:kernel} reweight distinct contributions to the score velocity. Theorem~\ref{thm:time} optimizes over schedules for these groups and Theorem~\ref{thm:path} asks what changes if we split one of them.

\paragraph{Why can the rare task lag?}
Under imbalanced sampling, a softmax transformer can learn dominant features before underrepresented ones \citep{huang}. Margin analyses describe which tokens attention selects \citep{margin}. Our starting point is a head that already selects the wrong token with high confidence. Competing gradients can delay learning through gradient starvation \citep{starve} or interference in reinforcement learning \citep{ray}. Softmax policy gradients can also take exponential time to converge \citep{li}. In bandits with shared features, convergence depends on which orderings the representation permits \citep{ordering,linBandit}. Here the slope in Section~\ref{sec:speed} measures how fast training on the frequent task can close a pre-existing gap while both tasks keep learning.

\paragraph{From a response matrix to a path.}
Tangent kernels describe training through the parameter Jacobian \citep{ntk}. Linearization can approximate training in wide networks \citep{lee} or under suitable scaling \citep{chizat}. In our comparison the score linearization is an explicit intervention. The softmax and trainable readout keep the predictor nonlinear. Group learning rates weight the induced kernel \citep{tanWeighted}. Related work asks when a gradient flow admits a closed description in intrinsic variables \citep{marcotteIntrinsic}. Here we ask whether the available rates can reproduce the response along one trajectory. Only one force acts at each time, so reproducing its velocity can require fewer adjustable rates than matching a full response matrix.

\newpage
\section{Discussion}
\paragraph{What does matching a waiting time establish?}
The 47 pilot cases show how easily a finite-budget advantage can disappear under a rate intervention. Even the asymptotic comparison depends on what we ask the rates to match. In our example a constant ratio of three suffices to attain the recovery exponent of the bilinear head at unit rates. A schedule that matches both margins under the common force reaches a ratio of five at the meeting and yields a much shorter wait once the rare force is restored. The slope obstruction in Figure~\ref{fig:theory}(b) survives both choices and every other nonnegative schedule for the original groups.

\paragraph{What should a comparison record?}
The first two rows of Figure~\ref{fig:timing} hold the expansion point fixed. Both mean waits increase after the delayed switch. The linearized head loses more time. The last two rows hold the rates and bilinear trajectory fixed. Continuing bilinear training until the switch and then taking the linearization changes which head recovers earlier on average. A comparison should therefore report both absolute waits, the budget and the times of release, linearization and intervention.

\paragraph{Limits.}
Our results condition on late release in a single head. Large margin differences can be almost invisible in saturated attention probabilities, so the curve obstruction implies no uniform risk gap. At finite scales a large initial advantage for the wrong key need not suffice for positive tracking rates (Appendix~\ref{app:finite}). Even when positive rates exist, small persistent errors can change waiting times by a constant factor (Appendix~\ref{app:online}). The experiments test structured perturbations and a limited set of schedules. How often these release states arise in jointly trained networks, and how the ranking changes under separate tuning of the heads, remain open.

The practical implication for a mechanism test is simple. Once a rate intervention recovers the missed target, measure how the margin on the already learned task changed along the way. That second measurement is what reveals the obstruction in this model.

\phantomsection\section*{Use of AI}\addcontentsline{toc}{section}{Use of AI}
ChatGPT and Codex assisted with mathematical derivations and drafted the paper.

\paragraph{Reproducibility.} A separate archive contains the simulation code, paired records, interval checks and scripts for rebuilding the figures and tables. Appendix~\ref{app:protocol} describes the protocols.

\endgroup

\clearpage
\appendix
\pdfbookmark[1]{Appendices}{appendices}
\appendixguide
\section{Forces and clocks}\label{app:forces}
All asymptotics concern $L\to\infty$ with fixed data unless a time limit is specified. We use $c_i,C_i$ for positive constants independent of the schedule within a given budget. For prescribed bounded measurable rates both systems have global solutions. Indeed, the readout equation
\begin{equation}\label{eq:read}
 \dot V=\lambda_V\sum_i\omega_i(p_i I-U_iV)\Sigma_i
\end{equation}
has a damping matrix $\lambda_V\sum_i\omega_i U_i\Sigma_i$ acting on the right. It is uniformly positive definite since $U_i\ge1/3$. Hence $V$ and the score gradients stay bounded. The remaining parameter velocities grow at most linearly. For measurable feedback we make claims about every realized solution with admissible rates. No uniqueness for arbitrary feedback laws is needed.

\paragraph{Exact derivatives.}
Let $j(z)=1+z+z^2$, $v_1=e^{-m}$ and $v_2=e^{-g}$. The target probabilities are $1/j(v_1)$ and $v_2^2/j(v_2)$, with $U_i=1-2v_i/j(v_i)$. Differentiation gives
\begin{align}
 F&=\frac{v_1[(1+2v_1)A_1-(1-v_1^2)B_1]}{j(v_1)^2},\label{eq:F}\\
 G&=\frac{\eps v_2[(2v_2+v_2^2)A_2+(1-v_2^2)B_2]}{j(v_2)^2}.
 \label{eq:G}
\end{align}
At $\Vi$, the defining identity $\Vi(\Sigma_1+\eps\Sigma_2)=\Sigma_1$ implies $A_1-B_1=H_0$. Write $\Sigma_1=NN^\top$, $\Sigma_2=N\Lambda N^\top$ by simultaneous congruence with diagonal $\Lambda>0$. Then $\Vi N=N(I+\eps\Lambda)^{-1}$. Each eigenvalue on the right lies strictly between zero and one, so $A_2(\Vi)>B_2(\Vi)>0$ by summing over the columns of $N$.

As long as both margins are positive, the forcing of $V-\Vi$ has norm $O(v_1+v_2)$. Uniform damping gives
\begin{equation}\label{eq:damping}
 \norm{V(\tau)-\Vi}
 \le e^{-c_1\tau}\norm{V(0)-\Vi}
 +C_1\int_0^\tau e^{-c_1(\tau-s)}(v_1+v_2)(s)\dd s .
\end{equation}
In particular \eqref{eq:force} holds uniformly until either $m<c_2L^2$ or $g<\log L$, for any fixed $c_2>0$. The bound is independent of the duration of this interval.

\Needspace{10\baselineskip}
\paragraph{Clock equations.}
Use $\sigma=\int_0^\tau F\dd t$, $x_0=L^2\sigma$ and $\xi=\int_0^\tau aG\dd t$ where $F,G>0$. Reserve $x$ for the factor in \eqref{eq:common}. Put
\[
 E=aB,\quad J=a^2C,\quad A=D-E,\quad K=J-E.
\]
Let $h=e^{g-m}$ in this appendix and $\zeta=hG/F$. Primes below denote derivatives in $x_0$. Equation~\eqref{eq:response} yields
\begin{equation}\label{eq:h}
 \begin{aligned}
 m'&=D-E\zeta/h, &\qquad g'&=E-J\zeta/h,\\
 h'&=-Ah-K\zeta, & \Delta'&=A+K G/F .
 \end{aligned}
\end{equation}
Here $\zeta=1+o(1)$ in the region of \eqref{eq:force}.

\paragraph{Terminal interval.}\label{app:tail}
The large-margin approximation stops before passage. Suppose $g$ reaches $\log L$ with $m\ge c_2 L^2$, $V=\Vi+o(1)$ and bounded normalized coefficients with $J$ bounded below by a positive constant. For any fixed $Y>\ars(1/2)$, \eqref{eq:G} gives $G\gtrsim\min(1,e^{-g})$ down to $-Y$ while $V$ is close to $\Vi$. As $F$ is exponentially small, $-\dot g\gtrsim L^2G$ and $|\dd m/\dd g|=O(1)$. Integrating gives duration $O(1/L)$ and displacement $O(\log L)$ in $m$. The bounded readout velocity and vanishing increments of $\sigma,\xi$ preserve the assumptions by continuity. For varying rates this argument requires the same coefficient bounds throughout the interval, which hold in the applications below. We never use $\zeta\sim1$ for bounded $g$.

\section{Optimal waiting under a cap}\label{app:budget}
\subsection{A lower bound for all schedules}
For \eqref{eq:plane}, $P,Q_b,R_b=1+O(L^{-1})$. At ratio $r$, the reference slope $E/D$ is $a(1+\rho r Q_b)/(1+rP)$. Its derivative has the sign of $\rho Q_b-P<0$ for large $L$. Hence the minimum slope is
\[
 q_L=a\frac{1+\rho R Q_b}{1+RP}.
\]
Write $m_0=m(0)$ and $\delta_0=g(0)-m_0$. Until $\delta=g-m$ first falls to a large fixed $\delta_b$, the force ratio is at most $C_2 e^{-\delta}$ and $m'\ge D/2>0$. Indeed these bounds follow on $m\ge m_0-O(1)$ from \eqref{eq:damping} and \eqref{eq:h}, and then imply $m\ge m_0$. This closes the first-exit argument. Dividing the margin velocities gives, almost everywhere,
\begin{equation}\label{eq:slope}
 \frac{\dd\delta}{\dd m}
 =\frac{E-JG/F}{D-EG/F}-1
 \ge q_L-1-C_3e^{-\delta}.
\end{equation}
All coefficients are uniformly bounded and $D$ is bounded below. Passage requires leaving this region.

If $R<r_c$, then $q_L>1+c_3$ for all large $L$. Taking $\delta_b$ large precludes exit. If $R=r_c$, stop first at $\delta=\theta L^2$ for fixed $0<\theta<a-1$. Until then the lower bound is $-O(1/L)$ and $m$ must increase by $\Omega(L^3)$ to reach that gap. Since $\dot m\le C_4L^2e^{-m}$, passage takes at least $\exp(\Omega(L^3))$ physical time if it occurs.

Now suppose $R>r_c$. Put $\nu=1-q_L$, bounded away from zero. The potential $\nu^{-1}\log(\nu e^\delta+C_3)$ has derivative at least $-1$ with respect to $m$ by \eqref{eq:slope}. Integrating gives $m_e\ge m_0+\delta_0/\nu-O(1)$ at exit. The final unit of growth before exit takes at least $c_4e^{m_e}/L^2$ time.

\Needspace{12\baselineskip}
\subsection{Attainment and the critical case}\label{app:critical}
We first justify using \eqref{eq:h} for the linearized system all the way to $g=\log L$. Under common positive rate bounds,
\[
 (m-g/a)'=(D-B)+(aC-aB)G/F.
\]
The two coefficients differ by $O(1/L)$ uniformly from $(1-\rho)\beta$ and $a[(d-1)\alpha+(1-\rho)\beta]$. Both are bounded below. On an initial interval $0\le x_0\le c_5 L^2$ with $c_5$ small, the gap $g-m$ remains at least $\delta_0/2$ by bounded derivatives there. Thereafter $m-g/a\gtrsim L^2$ because its initial value is $O(L)$. Thus $m\gtrsim L^2$ whenever $g\ge\log L$. This bootstrap also applies to the bounded schedules used below. Integrating $g'=E-JG/F$ bounds $\int G/F\dd x_0$ on any bounded clock interval. Thus if the clock stalled before exit, both margins would remain bounded and $F$ would stay bounded away from zero at fixed $L$, a contradiction.

Take a constant admissible pair at the cap when $R>r_c$. Then $A=D\nu>0$ and $K>0$, both bounded below. With $h_0=e^{\delta_0}$, integration gives
\[
 h=h_0 e^{-Ax_0}-K\int_0^{x_0} e^{-A(x_0-s)}\zeta(s)\dd s .
\]
Since $\zeta\ge1/2$, positivity forces exit by $x_0=\delta_0/A+O(1)$. Use $m\le m_0+Dx_0$ and $\dd\tau/\dd x_0\lesssim e^m/L^2$, then apply the terminal estimate. Together the bounds give
\begin{equation}\label{eq:opt}
 \inf_{\mathcal U_R}\log W_\lin
 =m_0+\frac{\delta_0}{1-q_L}-2\log L+O(1).
\end{equation}
Dividing by $L^2$ gives $1+(a-1)/(1-q(R))=SR/(R-r_c)$, proving \eqref{eq:budget}. Replacing $q_L$ by its limit inside \eqref{eq:opt} can lose order $L$. The same constant-pair argument applies to any fixed positive ratio above $r_c$, including ratios below one.

\paragraph{A narrow window at the threshold.}
Consider constant pairs in a compact positive set, possibly depending on $L$. Write $\mu=E-D$ and assume $\kappa_L=\mu h_0/K$ stays in a compact subset of $(-\infty,1)$. Then
\begin{equation}\label{eq:critical}
 \log W_\lin\sim D x_*,\qquad
 x_*=\frac{h_0}{K}\Phi(\kappa_L),\qquad
 \Phi(b)=\frac{-\log(1-b)}{b},\quad \Phi(0)=1.
\end{equation}
Indeed, on $0<h\le h_0$ the right side of $h'=\mu h-K\zeta$ is negative and bounded away from zero, with bounded magnitude. In time $Kx_0/h_0$, the normalized variable $h/h_0$ solves a linear equation with uniform additive error $o(1)$. The unperturbed solution from one has a simple zero at $\Phi(\kappa_L)$ with derivative $-1$. At exit ($g=\log L$) we have $h\le e^{-c_6L^2}$, so the exit clock satisfies $x_{\rm end}/x_*\to1$. Up to $(1-\theta)x_*$ with fixed $0<\theta<1$, $h\gtrsim_\theta h_0$ and $m=m_0+Dx_0+O_\theta(1)$. A lower bound from the last unit before this time and the global upper bound $m\le m_0+Dx_0$ give \eqref{eq:critical} as $\theta\downarrow0$.

For such long waits, a pointwise $o(1)$ error in $\zeta$ does not itself give an additive $o(1)$ error in the clock. We now bound its integral. Until $h=1$, $m\ge m_0+c_7x_0-C_5$, since $m'\ge D/2$ above a sufficiently large fixed $h$ and the remaining clock interval to one is bounded. Here $g\ge m$ and $\dot x_0\lesssim L^2e^{-m_0}=o(1)$. In \eqref{eq:damping} we may therefore bound $c_7(x_0(\tau)-x_0(s))$ by $c_1(\tau-s)/2$. The forcing contribution is $O(e^{-m_0-c_7x_0})$. Integrating $|\zeta-1|$ in $x_0$ costs $O((1+L^2\norm{V(0)-\Vi})e^{-m_0})$ up to $h=1$ and $o(1)$ on the remaining bounded interval. Variation of constants and $|\mu|x_{\rm end}=O(1)$ give additive $o(1)$ clock error. Equation~\eqref{eq:critical} concerns relative error in $\log W$, with no uniform claim at $\kappa_L=1$.

\Needspace{8\baselineskip}
For the running parameters take $M_b=\diag(L+p,.4)$, $f=v=e_1$, $k=(1.5,-1)^\top$ and $(\alpha,\beta)=(1,2)$. At $p=0$, $D=E=3$, $K=19/4+.32/L^2$ and $\log W_\lin\sim(12/19)e^{L^2/2}$. For fixed $p>0$, $A\sim p/L$. Bounding $\zeta$ between $1/2$ and $2$ in the integral formula gives $x_{\rm end}=(\delta_0+O(\log L))/A$. Up to any fixed fraction of this time $h$ stays exponentially large, so the same time comparison gives $\log W_\lin\sim3L^3/(2p)$. For fixed $p<0$, $\mu h_0$ diverges and $h$ increases from release, precluding passage. Thus even a constant ratio at the critical cap permits different outcomes.

\Needspace{12\baselineskip}
\section{The bilinear flow and its passage time}\label{app:arcs}
\subsection{The two arcs}
Let $Z_0$ stack the four row vectors obtained by transposing $q_1,q_2,M^\top f,M^\top\ell$ and dividing them by $L$. Set $\mathcal G=Z_0 Z_0^\top$. With $h_2=aG$, direct differentiation yields
\begin{equation}\label{eq:gram}
 \dot Z_0=\mathcal A Z_0,\quad
 \mathcal A=
 \begin{pmatrix}
 0&0&uF&-u\rho h_2\\
 0&0&u\rho F&-uh_2\\
 F&-h_2&0&0\\
 F&-dh_2&0&0
 \end{pmatrix}.
\end{equation}
The exact entries in \eqref{eq:response} are
\[
 D=\mathcal G_{11}+u\mathcal G_{33},\quad
 B=\mathcal G_{12}+\rho u\mathcal G_{34},\quad
 C=d\mathcal G_{22}+u\mathcal G_{44}.
\]
The entries $\mathcal G_{13},\mathcal G_{24}$ equal $m/L^2,g/(aL^2)$, respectively. Suppress $G$ in \eqref{eq:gram} and use $\sigma$ as time. From \eqref{eq:release} the limiting rows are $(s,t,x,b)^\top v^\top$, with $\dd s/\dd\sigma=ux$, $\dd x/\dd\sigma=s$, $\dd t/\dd\sigma=\rho ux$ and $\dd b/\dd\sigma=s$. This gives \eqref{eq:common}. The finite reference retains the true release matrix. It converges with its first two derivatives on bounded intervals, since the coefficient matrix is constant in this clock.

The normalized gap $(g-m)/L^2$ converges to $x(at-s)$, positive for $1\le s<S$ and zero at $S$. At the meeting point $(S,T,X,X)$ put $U=uX^2$. There
\[
 D-aB=(1-a\rho)U>0,\qquad aC-B=a(d-1)T^2+(a-\rho)U>0.
\]
On every compact earlier interval, both margins and $g-m$ exceed $c_8L^2$ in a small tube. Equations~\eqref{eq:damping} and \eqref{eq:force} bound $G/F$ there by $O(e^{-c_8L^2})$. Variation of constants in \eqref{eq:gram} prevents first exit from the tube. In a fixed meeting neighborhood the positive bounds on $A,K$ persist, giving $\Delta'\gtrsim1+G/F$. The transition estimate below puts the actual normalized factors at the meeting point up to $o(1)$ on exit at $\Delta=b_L=10\log L$.

Now suppress $F$ and use $\xi$ as time. The limiting equations are $\dd t/\dd\xi=-ub$, $\dd b/\dd\xi=-dt$, $\dd s/\dd\xi=-\rho ub$, $\dd x/\dd\xi=-t$. They give \eqref{eq:rare}. The product $tb$ decreases at rate $-C\le-|H|$, so it reaches zero transversely in finite clock time. After departure $s-at=(a-\rho)(T-t)>0$ and $x\ge b$, with $s,x$ bounded away from zero. Consequently $sx-atb>0$. On a short initial rare segment $K$ stays positive, so $\Delta$ increases and $F/G=O(L^{-10})$. On the rest of the limiting arc the normalized gap is bounded below away from zero. Applying variation of constants in $\xi$ first on the short segment and then on the remaining compact segment gives uniform $o(1)$ error through $g=\log L$. The terminal estimate in Appendix~\ref{app:forces} completes passage. The strict bounds on each segment justify the comparison up to its stated endpoint by first exit.

\Needspace{12\baselineskip}
\subsection{The transition integral}\label{app:time}
To retain the multiplicative constant in physical time, we locate the transition at finite scale. A star denotes the reference driven by the common force alone, evaluated when its two margins first agree at $M_*$. Define $\chi=D_*/A_*$, $\eta=K_*/A_*$ and $\psi=E_*/K_*$.
For the bilinear flow under consideration,
\begin{equation}\label{eq:beta}
 W_\bil\sim\frac{\exp(M_*)\,\eta^{-\chi}}{H_0L^2 A_*}
 \Bfn(\chi,1+\psi).
\end{equation}
Here $\Bfn$ denotes the Euler beta integral. The same derivation works for the constant linearized pair at a fixed supercritical ratio. We detail the error sizes since replacing $M_*$ by its leading term need not preserve this equivalent.

In the meeting neighborhood, up to $\Delta=-b_L$ we have $\int (G/F)\dd x_0=O(e^{-b_L})$ by changing variables to $\Delta$. Together with earlier separation and bounded propagation in $\sigma$, this gives margin errors $O(e^{-b_L})$ relative to the reference at equal clock. Taylor expansion about the finite meeting gives
\[
 m_-=M_*-\chi b_L+O(b_L^2/L^2)+o(1).
\]
Throughout the strip $|\Delta|\le b_L$, the clock increments $\dd\sigma$ and $\dd\xi$ integrate to $O(b_L/L^2)$, so the coefficients differ from their starred values by this order. The readout error is exponentially small there. Indeed the earlier margins are uniformly of order $L^2$, and a fixed positive interval in $\sigma$ before entry takes exponentially long physical time. Apply \eqref{eq:damping}.

Put $y=\eta e^\Delta/(1+\eta e^\Delta)$. Dividing the velocities in \eqref{eq:h} gives, uniformly,
\[
 \begin{aligned}
 \frac{\dd m}{\dd\Delta}
 &=\chi(1-y)-\psi y+O(b_L/L^2),\\
 m&=M_*-\chi\log\eta+\chi\log y+\psi\log(1-y)+o(1).
 \end{aligned}
\]
The integrated error is $O(b_L^2/L^2)+o(1)$. Since $\dot\Delta\sim L^2H_0A_* e^{-m}/(1-y)$ and $\dd\Delta=\dd y/[y(1-y)]$, the integral has density proportional to $y^{\chi-1}(1-y)^\psi$. The omitted beta-integral tails vanish uniformly because $\chi,\psi,\eta$ stay in a compact subset of $(0,\infty)$. Before entry, $\dot m\gtrsim L^2e^{-m}$ gives a cost $O(e^{m_-}/L^2)$. After exit $g_+=M_*-(1+\psi)b_L+O(1)$ and $-\dot g\gtrsim L^2e^{-g}$ to $\log L$, giving $O(e^{g_+}/L^2)+O(1/L)$ including the final interval. Both are negligible, proving \eqref{eq:beta} and hence \eqref{eq:biltime}.

For equal constant multipliers $(\alpha,\alpha r)$ in the two models, rescaling time by $\alpha$ only changes the readout rate to another fixed positive value. For $r>S-1$, the sign of $T_\bil(r)^2-T_\lin(r)^2$ is the sign of
\[
 (r+S^2-1)(r-S+1)^2-r^3
 =(S-1)^2\big[r^2-(2S+1)r+S^2-1\big].
\]
The smaller root lies below $S-1$. This proves \eqref{eq:cross}.

\subsection{Matching both common-force coefficients}\label{app:controlled}
Take the diagonal example from Section~\ref{sec:speed} and suppress $G$ only in the reference equations. For the bilinear reference $s=x=e^\sigma$ and $t=(1+s)/2$. The orthogonal entry $.4$ of $M_b$ has no effect on the common-force column because $M^\top f$ and the two queries remain parallel to $e_1$. Thus the exact normalized derivatives of $(m,g)$ in $\sigma$ are
\[
 D=2s^2,\qquad E=a s(t+s/2).
\]

\Needspace{12\baselineskip}
Since $P=Q_b=1$, the equations $\alpha+\beta=D$ and $a(\alpha+\beta/2)=E$ give exactly $(s,2s^2-s)$. Use this schedule in the comparator's own clock $\sigma$, held constant past $\log 4$. The reference margins agree up to the meeting, where $M_*=9L^2$, $D_*=18$, $E_*=15.75$ and $A_*=2.25$. The rare coefficient $K_*$ tends to $27.75$ for the comparator and $17.5$ for the target.

The normalized reference gap is positive on every compact subarc before the meeting and the rates have bounded derivatives in its neighborhood. Hence the strip proof applies with the same $O(b_L/L^2)$ coefficient variation. The ensuing linearized descent uses $K,J$ bounded below, so its remaining time obeys the same tail bound. With $\chi=8$, the beta recurrence in \eqref{eq:beta} gives
\[
 \lim_{L\to\infty}\frac{W_\lin}{W_\bil}
 =\prod_{j=1}^{8}\frac{15.75+17.5j}{15.75+27.75j}
 =0.0484888\ldots .
\]
This construction matches the reference driven by $F$. Once $G$ contributes, the different rare response changes the elapsed time. With the initialization and integration method of Appendix~\ref{app:protocol}, the ratios at $L=8,16,32$ were $.04665,.04804,.04838$. Halving the clock step from $.004$ to $.002$ changed each ratio by less than $2\times10^{-9}$.

\subsection{Why an earlier near encounter matters}\label{app:early}
A local crossing alone cannot justify \eqref{eq:beta}. Take the running linearized example with $M_b=\diag(c_LL,.4)$, $c_L=1-L^{-2}$, $\alpha=1$ and $\beta=7-8\sigma+3\sigma^2$ up to $\sigma=5/2$, held constant thereafter. Write $b(\sigma)=7\sigma-4\sigma^2+\sigma^3$. The reference margins satisfy
\[
 \begin{aligned}
 \bar m/L^2&=c_L+\sigma+c_L^2b(\sigma),\\
 \bar g-\bar m&=\frac12L^2(1-\sigma)^2(1-\sigma/2)
 -\frac12+\left(\frac12-\frac1{4L^2}\right)b(\sigma).
 \end{aligned}
\]
The first reference zero is at $2+O(L^{-2})$ with a transverse derivative and $\bar m/L^2\to9$. Yet the gap is $O(1)$ for $1-L^{-1}\le\sigma\le1$. With $\bar\delta=\bar g-\bar m$, \eqref{eq:h} gives
\[
 h e^{-\bar\delta}=1-\int_0^{x_0}K\zeta e^{-\bar\delta}\dd x_0 .
\]
If $g$ remained above $\log L$ until $\sigma=1$, the integral would grow at least linearly in $L$, contradicting positivity. For any fixed $\theta>0$ small, the integral is exponentially small through $1-\theta$. The actual margins then track the reference to $o(1)$ there by integrating $G/F$. Using $m\le\bar m$ up to exit and integrating over the last unit of $x_0$ before $1-\theta$ for the reverse bound gives $\log W/L^2\to1+1+b(1)=6$ as $\theta\downarrow0$. This example explains the full incoming-gap check in the bilinear proof.

\section{Proof of the curve criterion}\label{app:curve}
From here on, a star denotes the limiting junction of the two arcs in Appendix~\ref{app:arcs}. Write $M_-=\min(\rho,1/d)$, $M_+=\max(\rho,1/d)$. On the interior of $\RR$, $B/C$ is a weighted average of $s/(dt)$ and $\rho x/b$ with weights $dt^2$ and $ub^2$. Both terms are at least $M_-$ since $s\ge t$ and $x\ge b$. Extend the ratio by continuity to the endpoints using $C\ge|H|$.

\paragraph{Necessity.}
Suppose \eqref{eq:criterion} fails. Choose a compact interior segment and $M_+<c<1$ with $B/C>c$ on it. Along that segment the limiting decrease in $(m-cg/a)/L^2$ is some $\delta>0$, because $tb$ decreases and the slope is strictly greater than $c$. The bilinear convergence is uniform through the segment.

\Needspace{6\baselineskip}
From release through the end of the segment, both margins exceed a positive multiple of $L^2$. Any comparator with small enough uniform error inherits that bound. Surjectivity of the time change includes all intermediate times, so \eqref{eq:damping} ensures positive $F,G$ there.

For each of the two generating matrices of \eqref{eq:plane}, $D-cB$ and $cC-B$ are strictly positive for large $L$. Hence
\[
 L^{-2}\frac{\dd}{\dd\tau}(m-cg/a)
 =(D-cB)F+a(cC-B)G\ge0
\]
for every admissible nonnegative mixture. At least one endpoint then has normalized error at least $(\delta-o(1))/(2(1+c/a))$, unless the preceding small-error condition already fails. This gives a positive lower limit.

\paragraph{Sufficiency.}
Assume \eqref{eq:criterion}. We construct a schedule using one scalar coordinate on each arc. We extend each slope by its endpoint values outside the interval on which it is defined.

On $\CC$ express $h_c=B/D$ as a function of $sx$, which is strictly increasing with $s$. This is a weighted mean of $t/s$ and $\rho$, hence belongs to $[\rho,1]$. At the comparator's current $m/L^2$, set
\[
 \alpha=\frac{h_c-\rho}{1-\rho},\qquad \beta=1-\alpha.
\]
Then $D=1+O(L^{-1})$. Up to $\Delta=-b_L$, the derivative of $g/a$ with respect to $m$ is $h_c+O(L^{-1}+L^{-10})$. Integration over a bounded normalized interval gives $O(L^{-1})$ error relative to the limiting graph, including the initial discrepancy. To justify the stopping point, extend the graph just past the junction. The gap stays positive away from it and has a simple zero there, so entry occurs within $O(L^{-1}+b_L/L^2)$ in normalized position. The estimates hold first while both margins are large, and this graph bound keeps them large up to entry. Monotonicity and positive speed on each finite compact portion ensure entry in finite physical time.

In the transition strip $|\Delta|\le b_L$, set $(\alpha,\beta)=(0,1)$. Now $A,K$ have positive lower bounds because $a\rho<1$ and $a>\rho$. Thus $\dot\Delta\gtrsim L^2(F+G)$, and each margin changes by $O(b_L)$ through exit at $+b_L$.

On $\RR$ write $h_r=B/C$ as a function of $tb$. Its inverse parametrization is regular since $\dd(tb)/\dd\xi=-C\le-|H|$. If $\rho=1/d$, then $s>t$ and $x>b$ on the interior give $h_r>M_+$, inconsistent with the hypothesis. Otherwise evaluate $h_r$ at $g/(aL^2)$ and set
\[
 \theta=\frac{h_r-\rho}{1/d-\rho},\qquad
 (\alpha,\beta)=(\theta/d,1-\theta).
\]
The slope bounds give $0\le\theta\le1$. The endpoints are admissible because the original rates may vanish. We obtain $C=1+O(L^{-1})$, $B=h_r+O(L^{-1})$, and $aC-B$ bounded below. Thus $\Delta$ continues to increase while $F/G=O(L^{-10})$. Integrating $\dd m/\dd(g/a)$ as above gives uniform $O(L^{-1}+b_L/L^2)$ normalized error to $g=\log L$, with $m$ still of order $L^2$. Hold the last rates to passage and use the terminal estimate.

Finally align the two common portions by $m$, the rare portions by $g/a$, and the terminal portions by $g$, affinely rescaling the coordinate endpoints on each portion. Interpolate in time across the two short strips in margin space. The common and rare limiting graphs are uniformly continuous, the endpoint displacements vanish after normalization, and each strip has vanishing normalized diameter. This yields the required increasing bijection.

\Needspace{12\baselineskip}
\section{Exact tracking and its obstruction}\label{app:exact}
If margins match in physical time, \eqref{eq:read} gives the same readout. Therefore the projected velocities agree almost everywhere. In the transition put $z=aG/F$, $v_z=(1,-z)^\top$ and let $M_1,M_2$ be the two matrices of \eqref{eq:plane}. Their velocity columns have determinant
\[
 \begin{aligned}
 \Dt(z)&=\det(M_1 v_z,M_2 v_z)\\
 &=\rho Q_b-P+(dP-R_b)z+(R_b-d\rho Q_b)z^2 .
 \end{aligned}
\]
At a root the two vectors are collinear and $M_1v_z\ne0$ since $d>1$. The map $J\mapsto Jv_z$ from symmetric matrices onto $\R^2$ is surjective, so the preimage of the common output line is a plane. It contains the two independent generating matrices and is exactly their span. Its equation is
\begin{equation}\label{eq:normal}
 N_L(\HH)=C-dD-\frac{R_b-dP}{\rho Q_b-P}(B-D)=0 .
\end{equation}
If the target violates \eqref{eq:normal} when $z$ hits a root at $\tau_0$, project the velocity identity onto a fixed normal to the output line at $\tau_0$. The target component is bounded away from zero nearby for fixed $L$. Both projected columns are $O_L(|\tau-\tau_0|)$ along the smooth target. Consequently $|\alpha|+|\beta|\gtrsim_L|\tau-\tau_0|^{-1}$ almost everywhere nearby. Local integrability rules this out even for signed rates.

\paragraph{The exceptional surface.}
The limiting determinant is negative at zero and positive at one, with a simple root between them. The force ratio crosses every fixed compact positive range in the transition since $z\sim a e^\Delta$. At this first singular direction, \eqref{eq:normal} gives
\[
 \frac{N_L(\HH)}{T^2}\ \longrightarrow\
 \frac{a-1}{1-\rho}\big[d((a+1)\rho-1)-a\big].
\]
The only cancellation occurs at $\rho=(a+d)/[d(1+a)]$. Then $d>a^2$ by $a\rho<1$, and $d\rho>1$. The limiting quadratic opens downwards and has a second simple root above one. Both roots persist at finite scale.

Between the last lower hit before the first upper hit and that upper hit, $z$ remains in a compact positive range. Let $h_d=d-a^2>0$. Differentiate \eqref{eq:normal} in the clock $\sigma$. For clarity, write $N_L$ as a linear functional of $\mathcal G$ through \eqref{eq:gram}. Its derivative is that same functional applied to
\[
 \mathcal A_0\mathcal G+\mathcal G\mathcal A_0^\top,\qquad
 \mathcal A_0=\mathcal A/F .
\]
Substitute the limiting Gram matrix $v_*v_*^\top$ here with $v_*=(aT,T,X,X)^\top$ local to this calculation. Keeping $z$ variable and substituting the exceptional $\rho$ gives
\[
 \begin{aligned}
 \frac{a(a+1)}{uXT}\frac{\dd N_L}{\dd\sigma}
  &=(a-1)h_d+z\,\mathcal P+o(1),\\
 \mathcal P&=2a(a^2-1)^2+a(a-1)(3a+4)h_d+(a+1)h_d^2 .
 \end{aligned}
\]
The error is uniform by boundedness of $\mathcal A_0$ and convergence of the Gram matrix and plane coefficients. This derivative is strictly positive. In particular the finite normal cannot vanish at both hits. Comparing derivatives matters here. The two hits are only $O(L^{-2})$ apart in $\sigma$, whereas the release assumption allows $O(L^{-1})$ errors in normalized factors. This proves the impossibility part of Theorem~\ref{thm:path}.

\Needspace{13\baselineskip}
\section{What split query rates can realize}\label{app:split}
Denote the shared rate by $b_s$ and the private rates by $p,q$. For fixed matrix rate $\alpha$, their response is
\[
 \HH_s=\alpha M_1+
 \begin{pmatrix}
 P(b_s+p)&Q_b b_s\\ Q_b b_s&R_b(b_s+q)
 \end{pmatrix}.
\]
Given a symmetric response $(D,B,C)$, the unique solution for large $L$ is
\begin{equation}\label{eq:solve}
 b_s=\frac{B-\alpha}{Q_b},\qquad
 p=\frac{D-\alpha}{P}-b_s,\qquad
 q=\frac{C-d\alpha}{R_b}-b_s .
\end{equation}

\subsection{Necessity and a positive construction}
On common interiors $z\to0$, and on rare interiors $z\to\infty$. Bounded rates realizing the path must therefore match the first limiting column on $\CC$ and the second on $\RR$. To use an almost-everywhere identity at an interior point, choose times in its full-measure set whose arc coordinates approach that point as $L$ grows. Taking limits in the two columns forces $b_s\to B-\alpha$ on both, $p\to D-B$ on the common arc and $q\to C-B-(d-1)\alpha$ on the rare arc. By continuity the common positive lower bound extends to the endpoint constraints. This yields $\alpha<A_{\pa}$. For operator matching one must also test $q$ on $\CC$, where
\[
 C-B=(d-1)t^2+(1-\rho)\{u+(s-1)(s+1-t)\}.
\]
Its minimum is at release. This yields the extra ceiling in $A_{\op}$. On both arcs $D-B=s(s-t)+ux(x-\rho b)>0$.

For operator matching insert the finite bilinear response directly into \eqref{eq:solve}. All limiting rates are strictly positive under the stated ceiling. For path tracking let $n=D_*+C_*$ at the limiting junction, and put
\[
 e=\frac{(aG,F)^\top}{\norm w},\qquad
 \widehat\HH=\HH+(n-\tr\HH)ee^\top .
\]
Use \eqref{eq:solve} on $\widehat\HH$. Since $e^\top w=0$, the actual velocity is unchanged. On the common interior only the limiting $C$ changes, to $n-D\ge C_*$. On the rare interior only $D$ changes, to $n-C\ge D_*$. These inequalities follow from monotonicity of $D$ on $\CC$ and $C$ on $\RR$. Also $B\le B_*$ on both arcs by their parametrizations. Thus the unused diagonal entry is at least its junction value, while the off-diagonal entry is no larger. These bounds preserve the positive slack in the remaining private rate. At the junction the correction tends to zero regardless of $e$. At the terminal point $F/G\to0$ by the terminal estimate. The denominators in \eqref{eq:solve} converge to one, and every subsequential limit of the rates is strictly positive. Compactness gives uniform bounds for all sufficiently large $L$. Equality in either ceiling would lose the required uniform slack.

\Needspace{12\baselineskip}
\subsection{Minimum affine dimension}
For each release allow a fixed affine subspace of $(b_s,p,q)$ containing every rate vector used, with orientation and offset allowed to depend on the release. A path constructed above lies in the plane
\[
 (P+R_b)b_s+Pp+R_bq=n-(1+d)\alpha .
\]
On the common interior the first column satisfies $D=2s^2+u-1$ and $B=\rho D+(1-\rho)s$. Any three distinct $s$ give noncollinear points. A line of rates maps affinely to a line or point in this column, whose three-point area determinant is zero. Taking limits contradicts the required noncollinearity.

For operator matching, if a plane contained all limiting response triples it would be a graph $C=c_1D+c_2B+c_3$ by the first-column test. Comparing powers of $s$ on $\CC$ gives $c_1=(1-3d\rho^2)/2$ and $c_2=2d\rho$. On $\RR$ the functions $1,t,t^2,b$ are independent since $\sqrt{(H+dt^2)/u}$ cannot be polynomial on an interval for $H\ne0$. Matching the terms in $t$ and $b$ requires
\[
 2\rho c_1+c_2=0,\qquad 2c_1/d+\rho c_2=0.
\]
For $\rho=0$ the second fails. Otherwise they imply $c_1=-d$ and $d\rho^2=1$, hence $c_1=-1$, contrary to $d>1$. Four affinely independent points persist at finite scale. This also excludes release-dependent planes. Equation~\eqref{eq:solve} attains three dimensions.

\paragraph{Two examples.}
At $(a,\rho,u)=(3/2,1/2,1)$, $S=3$ and $T=2$. For $d=13/9$, $H=29/9$, $s=2+t/2$, $b=\sqrt{29+13t^2}/3$ and $x=(12+9b)/13$ on $0\le t\le2$. Substitution gives the interior witness in Section~\ref{sec:path} and
\[
 C-B=\frac3{26}(b-2)^2+\frac{31}{18}\left(t-\frac{18}{31}\right)^2
 +\frac{2513}{3627}>\frac23 .
\]
The common minimum of $B$ is $3/2$, and the rare minimum at $t=0$ is $(4\sqrt{29}+29)/26>3/2$. This gives both ceilings. At $d=6$, $H=-15$, $t\ge\sqrt{5/2}$ and $x=5/2+b/6$. Since $s\le2t$,
\[
 \frac{C}{2}-B\ge t^2+\frac5{12}\left(b-\frac32\right)^2-\frac{15}{16}>0 .
\]
Here $B>1.5$ on $\RR$ and $C-B\ge4t^2+11(b-15/22)^2/12-75/176>7.5$. These inequalities yield \eqref{eq:criterion} and the two distinct ceilings. This example lies on the exceptional surface of Appendix~\ref{app:exact}.

\subsection{Online implementation and timing sensitivity}\label{app:online}
Initialize a symmetric register at the target release $\mathcal G(0)$. Evolve $\dot{\mathcal G}=\mathcal A\mathcal G+\mathcal G\mathcal A^\top$ using the comparator's own $F,G$ in \eqref{eq:gram}. The entries satisfy
\[
 (\dot{\mathcal G}_{13},\dot{\mathcal G}_{24})^\top=\HH(\mathcal G)w .
\]
Applying the trace construction to this register therefore keeps $m/L^2-\mathcal G_{13}$ and $g/(aL^2)-\mathcal G_{24}$ identically zero. Local uniqueness where $w\ne0$, continued along the known target to passage, realizes the tracking schedule. Ten symmetric entries suffice. We make no minimality claim about this memory.

\Needspace{10\baselineskip}
To quantify sensitivity, take the diagonal example of Section~\ref{sec:tests} with $u=\alpha=1$. At each instant add $\eta_0=\lambda/L^2$ to the computed $p$ and subtract $\eta_0/R_b$ from $q$, for fixed real $\lambda$. Since $P=Q_b=1$, the trace is preserved. The actual response on $w$ changes by $\eta_0\diag(1,-1)w$. Thus
\[
 m/L^2=\mathcal G_{13}+\eta_0\sigma,\qquad
 g/(aL^2)=\mathcal G_{24}+\eta_0\xi .
\]
For the meeting calculation we compare $m/L^2$ with $g/L^2$, multiplying the second identity by $a$. With $G$ suppressed, these quantities are exactly $e^{2\sigma}+\eta_0\sigma$ and $ae^\sigma(1+e^\sigma)/2$. At $\eta_0=0$ they meet at $\log3$ with derivatives $18$ and $15.75$. The meeting clock therefore has derivative $-\log(3)/(18-15.75)$ with respect to $\eta_0$. Substituting back gives
\[
 M_{\eta_0}=9L^2-7\lambda\log3+o(1).
\]
The normalized register on bounded clock intervals has bounded linear propagation. The added coordinates have bounded clock derivatives of size $O(L^{-2})$. Hence the earlier separation, positive crossing coefficients and transverse terminal bound of Appendix~\ref{app:arcs} persist. In particular up to strip entry the integrated rare perturbation is $O(e^{-b_L}/L^2)$ in the normalized state. Inside the strip the coefficient change from the limiting junction is $O((1+b_L)/L^2)$, and the integrated log error is $o(1)$. On the rare arc the same compact-interval estimate preserves the positive gap off the junction and the positive rate slack. Applying \eqref{eq:beta} to these perturbed equations gives $W_{\eta_0}/W_0\to3^{-7\lambda}$. For $\lambda=.1$ this is about $.4635$. Uniform positivity alone gives little protection against this specific persistent bias.

\section{Long-time behavior and the release assumption}\label{app:long}
\subsection{Separation at unit rates}
Assume \eqref{eq:release}, $0\le\rho<1/a$ and \eqref{eq:H}, with $\alpha=\beta=u=1$ and $r_c>1$. Assume also
\[
 R_{\rm good}=\frac{\eps^2}{2}\tr\big[
 \Sigma_2(\Sigma_1+\eps\Sigma_2)^{-1}\Sigma_2\big]<\eps/6.
\]
We show that at any sufficiently large fixed $L$ the two losses tend to different limits. For the linearized system, \eqref{eq:slope} gives $\delta\ge\delta_0+c(m-m_0)$ and $m'\ge c$ for some $c>0$. If $m$ stayed bounded, $x_0$ and $g$ would also be bounded by \eqref{eq:h}, which keeps $F$ bounded away from zero at this fixed $L$. Therefore $m,g\to\infty$ and $V\to\Vi$ by \eqref{eq:damping}. The rare target mass tends to zero and the weighted contribution of the rare row tends to $\eps(1+B_2(\Vi))/2>0$.

For the bilinear flow the unweighted row loss equals
\begin{equation}\label{eq:square}
 \frac12\left(1-\frac{p_i^2}{U_i}\right)+
 \frac{U_i}{2}\left\lVert\left(V-\frac{p_i}{U_i}I\right)\Sigma_i^{1/2}\right\rVert_F^2 .
\end{equation}
For $p_i\le1/2$, $U_i\ge p_i^2+(1-p_i)^2/2$ implies the first term is at least $1/6$. The risk at perfect attention and readout $\Vi$ is $R_{\rm good}$ by direct substitution. Choose $Y$ large and then $L$ large. The continuation to $g=-Y$ in Appendix~\ref{app:forces} retains $m\gtrsim L^2$ and $V=\Vi+o(1)$. The risk there is below $\eps/6$ with fixed slack. Descent and \eqref{eq:square} then keep both target masses above $1/2$ by a fixed positive margin.

\Needspace{11\baselineskip}
It remains to exclude an imperfect limiting prediction. Set $b_i=-\nabla_{z_i}\loss$. Since $\Gamma\succeq(1-\rho)I$, energy dissipation gives
\[
 \int_0^\infty\left(\sum_i\norm{M^\top b_i}^2+
 \norm{\nabla_V\loss}_F^2\right)\dd\tau<\infty .
\]
Also $\int_0^\infty\norm{\dot q_i}^2\dd\tau<\infty$, whence $\norm{q_i}=O(1+\sqrt\tau)$. There are times $\tau_n\to\infty$ when the displayed integrand times $\tau_n$ tends to zero, since otherwise the integral would diverge. Along a further subsequence probabilities and the bounded readout converge, $\nabla_V\loss\to0$, and $z_i^\top b_i=q_i^\top M^\top b_i\to0$.

For the rest of the argument, denote subsequential limits by the same symbols. Subtract the target logit in the centered softmax derivative. With $d_j=\log(p_i/P_{ij})$ for $j\ne1$, the radial condition becomes
\[
 (U_iB_i-p_iA_i)\sum_{j\ne1}P_{ij}d_j
 =B_i\sum_{j\ne1}P_{ij}^2d_j .
\]
Products with $P_{ij}=0$ extend by zero. By \eqref{eq:read} and the congruence in Appendix~\ref{app:forces}, $VN=N\diag(c_j)$ with
\[
 c_j=\frac{p_1+\eps p_2\Lambda_j}{U_1+\eps U_2\Lambda_j}.
\]
Each $c_j$ lies between the two $p_i/U_i$. The ratio $B_i/A_i$ is a weighted mean of the $c_j$ with positive weights proportional to $c_j\norm{N_{\cdot j}}^2$ times $1$ or $\Lambda_j$ according to the row. If any row is imperfect then $U_i\le p_i^2+(1-p_i)^2<p_i$ there. A maximizing row for $p_i/U_i$ must be imperfect. Its radial identity forces $B_i/A_i>p_i/U_i$ since both sums are positive, a contradiction. Both targets therefore have limiting mass one and $V=I$ on this subsequence. Monotonicity forces the full risk to zero, and \eqref{eq:square} gives the same limits along the entire trajectory.

\subsection{One way to obtain the release family}
Training with a single shared query can produce \eqref{eq:release} if it starts sufficiently far into the wrong selection. Let $q=L_0v_0$, $\norm{v_0}=1$, $M=L_0 f v_0^\top+O(1)$ and $V$ sufficiently near $\Vi$, with fixed large $L_0$. Use full sharing and unit group rates. Write $X_0=M^\top f$, $Z_\perp=(I-ff^\top)M$ and $D_0=L_0e^\sigma$. With derivatives in $\sigma$, neglecting $G$ gives $X_0'=q$ and $q'=X_0$.

To control the error, temporarily bound $\norm{X_0+q-2D_0v_0}$ and $\norm{X_0-q}$ by $\delta D_0$ for fixed small $\delta$, and $\norm{Z_\perp}$ by its initial value plus one. Then $m,g-m\gtrsim D_0^2$. Damping keeps $V$ close and \eqref{eq:F}--\eqref{eq:G} bound
\[
 \norm{X_0'-q}+\norm{q'-X_0}+\norm{Z_\perp'}
 \lesssim D_0 e^{-cD_0^2}.
\]
Integrate the equations for $X_0\pm q$ against $e^{\mp\sigma}$. Even the larger weighted error has integral $O(e^{-c'L_0^2})$, improving the temporary bounds. The clock cannot stay bounded since this would keep the scores bounded and $F$ positive uniformly in time. Thus $X_0-q=O(e^{-\sigma})$, $Z_\perp=O(1)$ and $V\to\Vi$. Releasing at $L=\norm q$ and $v=q/L$ gives the asserted family. This construction starts inside the region of wrong selection. The probability of entering that region from random initialization remains open.

\Needspace{22\baselineskip}
\section{Experiments and reproducibility}\label{app:protocol}
We use $\eps=.02$, $\lambda_V=1$ and
\[
 \Sigma_1=\diag(.8,.2),\qquad
 \Sigma_2=\begin{pmatrix}.5&.3\\.3&.5\end{pmatrix}.
\]
Thus $H_0\simeq.0184261$ and $R_{\rm good}/\eps\simeq.02018$. For multiple rare rows we divide the total weight equally and use $\Sigma_2$ for each. Intervals quantify sampling variation over generated tasks and initial states. Population gradients integrate out the values.

\subsection{The initial rate intervention}\label{app:pilot}
For seeds $i=7200,\ldots,7263$, use NumPy's default generator with seed $411870+i$. Start with $f=e_1$ and $k=(a_0,-b_0)^\top$ in two dimensions, where $a_0,b_0$ are independent uniform draws on $[1.38,1.62]$ and $[.85,1.15]$. Add independent Gaussian noise of standard deviation $.04$ to every coordinate of the six keys. Label the original positions $T,U,V'$ in that order. Write $r=x_{2V'}-x_{2U}$ and add a fourth rare key
\[
 x_{2W'}=\frac12(x_{2V'}+x_{2U})
 +(-1)^{i+1}\frac{.04}{\norm r}(-r_2,r_1)^\top
\]
carrying the same value as $V'$. These two positions contribute the square of their combined mass to the output energy. The independent three-key force formulas do not apply to this pilot.

Initialize a uniform unit query, a $2\times2$ matrix with independent $\mathcal N(0,.045^2)$ entries and $V=I$. Train with full sharing for 160, 400 or 1,600 steps of size $.25$. Each prefix branches at $\rho=.35$ and $.45$ and again into the two score models. Both start at unit multipliers. With 64 seeds this gives 384 paired settings. In the first million updates both crossed in 257, only the bilinear head in 47, only the linearized head in zero, and neither in 80. We extended only the 47 discordant linearized trajectories. Of these, 21 passed by ten million updates and 16 later. The other ten have interval bounds excluding passage forever under the original update. The 80 joint non-hits remain unresolved.

The two introductory examples were selected retrospectively from the 47. Both use a 400-step shared prefix and $\rho=.45$. They come from different seeds (7235 and 7247), hence different keys and release states. At a million steps the linearized target masses were $1.4198\times10^{-11}$ and $1.4355\times10^{-11}$. For seed 7235 the interval calculation brackets first passage between 330,439,000 and 506,321,805 updates. For seed 7247 the invariant region described below excludes passage. The paired comparisons in Figure~\ref{fig:timing} use separate validation data.

For the pilot intervention we returned to the original release state and changed only the linearized head's rates from $(1,1)$ to $(.5,2)$ after 1,000 updates. All 47 passed by one million updates. Seed 7247 at the above setting now passes at step 91,255. Its bilinear counterpart passes at step 804,752.

\paragraph{Bracketing delayed passage.}
For each of the 37 eventual hits, we enclose the first 500,000 linearized updates step by step. We then bound increments over successive intervals of $m-g$ and later $-g$, allowing for steps that cross an interval boundary. The lower time bound uses the positive margin of $V'$ over the target and the upper bound uses a verified target mass above one half. Two interval grids give consistent bounds. These calculations enclose the discrete recurrence.

\Needspace{11\baselineskip}
\paragraph{Scope of the computer-assisted check.}
The interval calculations take the binary64 keys and initial factors as exact inputs, use rational covariances and rates, and enclose the real-arithmetic recurrence. They cover the shared prefix and finite steps. For the ten non-passage cases, finite enclosures exclude hits through 500,000 steps. The following invariant region covers all subsequent steps. Define $m,m_{V'}$ to be the common $T$ margins over $U,V'$, and $g,g_T,g_{W'}$ to be the rare $V'$ margins over $U,T,W'$. The tail check takes positive lower bounds at entry on
\[
 m,\ m_{V'}-m,\ g,\ g_T-g,\ g_{W'},\ g-g_{W'},\ g-m .
\]
Include the entrywise box $|V-\Vi|\le1/2000$. For step size $h_s=1/4$, divide each increment by $h_s e^{-m}$. The identical values at $V',W'$ cancel the gradient term for direct exchange between these positions. Factoring $e^{-g}$ out of the remaining rare terms leaves $e^{-(g-m)}$ after normalization. Each exponential of a negative listed margin lies between zero and the exponential of its negative lower bound. This yields bounds on the entire unbounded region. The normalized lower bounds exceed $.00144$ for each increment, and the updated readout box has inward slack above $.000021$. The bounds are invariant by induction. In particular $g_T>0$ rules out passage. These certificates refer to the specified ten inputs and original rates only.

\Needspace{10\baselineskip}
\subsection{Perturbed panels and matched interventions}
Use dimension 16 and width 8. The first two coordinates follow the same perturbed six-key construction, without the copied position. Add an independent vector of length $.55$ in the remaining coordinates to the last common key and first rare key. Let $H_f=x_{11}-x_{12}$ and $f_0=H_f/\norm{H_f}$. For the nine-key panel add six keys per row. Relative to the first common or last original rare key, each added offset is
\[
 -c\,a_i H_f+b_0' v_\perp,\quad
 a_1=1,\quad a_2=\frac{(x_{23}-x_{22})^\top H_f}{\norm{H_f}^2}.
\]
Here $c$ is uniform on $[1.15,1.95]$, $b_0'$ on $[.8,1.6]$ and $v_\perp$ uniform on the unit sphere perpendicular to $f_0$. An earlier near-distractor test used $c\in[.55,1.35]$ and gave 89 linearized and 87 bilinear passages in 96 settings by 200,000 updates at unit rates. Thus the results depend on distractor placement.

For each additional rare row draw a center with independent $\mathcal N(0,.04^2)$ coordinates and let $k'=a_0 H_f+b_0 v_\perp$ with fresh draws. Relative to the center the offsets are $-k'+.55v_\perp'$, zero and $k'$, with an independent perpendicular direction $v_\perp'$. The matrix entries have standard deviation $.045\sqrt{2/8}$ and the query is uniform on the unit sphere. Start with $V=I$. The generator uses NumPy streams initialized by the entropy vector $(70219,\text{seed},\text{component})$ in SeedSequence. For multiple rows each query gradient combines its private component with the sum of all row gradients at weights $1-\rho$ and $\rho$.

The original panel used seeds 35100--35147. Table~\ref{tab:rates} uses 81500--81547. We explored the high-ratio timing question on this second sample before evaluating the contrast on seeds 81548--81595. All cohorts share the same generator. For the exploratory projection use $a_2$ above in place of $a$ in $S$ and \eqref{eq:cross}, with each sample's $\rho$. The prediction favored linearized training in all 96 three-key comparisons at ratio eight. The exploratory and validation cohorts are kept separate.

\clearpage
\begingroup\setlength{\intextsep}{11pt}\setlength{\textfloatsep}{13pt}
\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
Sample & $(\alpha,\beta)$ & 3 keys & 9 keys & 3 rare\\
\midrule
Original & $(1,1)$ & 56/69 & 48/57 & 66/138\\
 & $(.5,2)$ & 83/85 & 73/76 & 258/274\\
 & $(.4,1.6)$ & 82/84 & 71/74 & 243/267\\
 & $(1.25,1.25)$ & 57/69 & 49/59 & 78/151\\
\midrule
Fresh & $(1,1)$ & 74/82 & 62/73 & 66/129\\
 & $(.5,2)$ & 93/95 & 88/89 & 255/265\\
 & $(.4,1.6)$ & 91/95 & 87/88 & 252/258\\
 & $(1.25,1.25)$ & 77/84 & 66/74 & 78/153\\
\bottomrule
\end{tabular*}
\caption{Linearized/bilinear passages with the same multipliers for both models after 1,000 unit-rate updates. Denominators are 96, 96 and 288. The last two controls separate the ratio from the sum of the two multipliers. Equal sums do not ensure equal update norms.}
\label{tab:controls}
\end{table}

\paragraph{Pairing and censoring.}
The clock starts when private queries become available. Hits at release count at zero. Assign non-hits the cap only in computing capped times. Average paired contrasts within each seed over the two sharing fractions and all rare rows. Resample the 48 seed blocks with replacement using 20,000 draws (NumPy seed 12824) and report percentiles 2.5 and 97.5. For a difference of differences, first subtract the two paired differences within the same block. No adjustment for multiple comparisons was applied. A hit need not persist and different rare rows may hit at different times.

\paragraph{Changing the expansion point.}
For re-expansion at step $s=1000$, copy $(M_s,q_{i,s},V_s)$ from the bilinear head. Its comparator uses $M_s q_i+(M-M_s)q_{i,s}$ thereafter. This preserves the distinct anchor for each row and does not reset elapsed time. The delayed and re-expanded comparisons share their bilinear arm. Halving the post-release step to $.125$ and doubling the intervention index and horizon preserved all six joint-hit winner counts in Table~\ref{tab:validation}. Expressed in original step units, the largest shift in $D_h$ was $2.948$ steps after rounding.

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
Keys & Protocol & Hits & Earlier & \makebox[11em][c]{$D_h$ [95\% interval]}\\
\midrule
3 & Immediate & 95/95 & 0/95 & \gapinterval{-591}{-862}{-392}\\
 & Delayed & 92/92 & 88/92 & \gapinterval{7{,}131}{4{,}632}{9{,}942}\\
 & Re-expand & 92/92 & 1/92 & \gapinterval{-598}{-754}{-470}\\
\midrule
9 & Immediate & 89/89 & 0/89 & \gapinterval{-1{,}550}{-2{,}045}{-1{,}175}\\
 & Delayed & 82/84 & 65/82 & \gapinterval{7{,}043}{4{,}415}{9{,}941}\\
 & Re-expand & 84/84 & 0/84 & \gapinterval{-1{,}213}{-1{,}448}{-995}\\
\bottomrule
\end{tabular*}
\caption{Validation at ratio eight and $h=200{,}000$. Hits give linearized/bilinear counts out of 96. Earlier counts bilinear wins among joint hits only. The last column includes every pair.}
\label{tab:validation}
\end{table}

For each integer budget $h$, the sum of capped waits at $h+1$ equals the sum at $h$ plus the number still without a hit at $h$. This computes the entire post hoc scan directly from the first-hit indices. The minimum delayed-minus-immediate contrast over $10{,}000\le h\le200{,}000$ is $336.06$ steps on three keys and $386.69$ on nine. We do not infer a population switching threshold or simultaneous coverage from this scan.

\endgroup
\Needspace{15\baselineskip}
\subsection{Changing correlations at fixed attention}\label{app:copy}
In a separate nine-key test, mask the six additional keys on each row throughout the prefix. At release expose distant common and near rare competitors. Fix the keys and vary the extra rare values as $Y_j=\theta Y_{V'}+\sqrt{1-\theta^2}Y'_j$ with independent copies $Y'_j$. All release probabilities and the readout are identical across conditions. If the correlation matrix of the values is $R_Y$, the output energy factor becomes $P^\top R_Y P$ for the rare probability vector $P$. The gradient term exchanging mass between two positions is proportional to the difference between their entries in $R_YP$. At $\theta=1$ the rows of $R_Y$ for the copied positions and $V'$ coincide, removing that contribution.

We use a 400-step prefix and evaluate both models at unit rates for $\rho=.35,.45$. Across 96 further seeds (50100--50195) the median within-seed ratio of rare score-gradient norms at independence versus copying was $8.68$. With independent values each model reached half attention in 190 of 192 settings. With exact copies the counts fell to 85 for the linearized head and 121 for the bilinear head. The change in the bilinear-minus-linearized passage gap was $18.75$ percentage points $[13.54,23.96]$ at 200,000 updates. We resampled 96 whole seeds 20,000 times (NumPy seed 529781) and used the 2.5th and 97.5th percentiles. Copying changes multiple loss terms simultaneously. It probes the variance mechanism without isolating one unique pair of competitors.

\Needspace{12\baselineskip}
\subsection{Numerical integration and a finite-scale failure}\label{app:finite}
For Figure~\ref{fig:theory}(a), initialize $V=\Vi+.015I/L$. Use $L=2,3,4,6,8,12,16,24,32$ and $r=3,4,5,r_\times,6,8,16$. Advance a clock of speed $H_0 L^2(e^{-m}+e^{-g})$ and accumulate physical time in log space. Use fourth-order Runge--Kutta for the factor or margin step between two readout half steps. Each half step solves the fixed-score linear readout equation by matrix exponentiation, replacing it by equilibrium for physical half steps above $e^{6.6}$. Locate passage by 40 bisections within the last step. Across 252 integrations the maximum change in $\log W$ on halving the clock step from $.015$ to $.0075$ was $.00340$ or less. This refinement check estimates sensitivity to the clock step.

\paragraph{A finite-scale obstruction.} We tested the split construction on a release state obtained by training. In the running two-dimensional geometry use $\rho=.5$, $u=1$ after release. From a uniform unit query, independent $\mathcal N(0,.045^2)$ matrix entries and $V=I$, train a shared query for 1,600 steps of size $.25$. Use the first draw from NumPy seed 2026122812. At a sampled point on the bilinear trajectory ($\log(1+\tau)\approx11.7227$), remove the unit matrix contribution and normalize by $\norm w$. At relative tolerance $10^{-10}$ the required residual velocity is approximately $(.369,1.042)$ and the shared column is $(-.744,-.702)$. The private common column has second coordinate zero and the private rare column has negative second coordinate. No nonnegative combination can match the positive second coordinate. A direct factor integration in $\log(1+\tau)$ with Radau at relative tolerances $10^{-8}$ and $10^{-10}$ gave the same sign obstruction. This is numerical evidence of infeasibility at finite scale. It does not certify the signs by interval arithmetic. Although the release has $g>m>0$ ($g=6.65$, $m=4.70$, $L=2.28$), applying the asymptotic construction here would require additional justification.

\end{document}